\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{crossblue}{RGB}{24,70,146}
\definecolor{citegreen}{RGB}{0,104,74}
\definecolor{urlpurple}{RGB}{117,40,145}
\usepackage[
  colorlinks=true,
  allcolors=crossblue,
  linkcolor=crossblue,
  citecolor=citegreen,
  urlcolor=urlpurple,
  breaklinks=true,
  pdftitle={Every infinite selection of prime pairs gives an irrational Lambert sum},
  pdfauthor={twinheterodox}
]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\TT}{\mathcal T}
\newcommand{\DD}{\mathcal D}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\BB}{\mathcal B}
\newcommand{\listV}{\mathcal V}
\newcommand{\dZ}{\delta_{\Z}}
\newcommand{\ind}{\mathbf 1}

\title{Every infinite selection of prime pairs\\
       gives an irrational Lambert sum}
\author{twinheterodox\\{\small Prepared with Codex}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For every integer \(b\ge2\) and every infinite set \(E\) of unordered
pairs of distinct primes, we prove that
\(\sum_{\{p,q\}\in E}1/(b^{pq}-1)\) is irrational. Each pair can be
selected separately: there is no condition on how many partners a
prime has or on the reciprocal sum of the selected products. At base
two this proves the assertion asked about by Erd\H{o}s and Graham for
every infinite set of exponents consisting of products of two
distinct primes.
\end{abstract}

\section{Which pairs may we keep?}\label{sec:intro}

Start with the sum of \(1/(2^{pq}-1)\) over unordered pairs of distinct
primes. Pair off the primes in increasing order, keeping \(\{2,3\}\),
\(\{5,7\}\), \(\{11,13\}\), and so on. Every prime now occurs. We can still
choose whether to include \(\{2,7\}\), whether to include
\(\{3,11\}\), and so on, making a separate decision for every
remaining pair. Could one of these choices give a rational sum?
Knowing that the sum over \emph{all} pairs is irrational
\cite[Theorem~1]{products} does not answer this question. We prove
that every infinite selection gives an irrational sum, whether or not
it uses every prime.

\begin{theorem}\label{thm:main}
Let \(b\ge2\) be an integer and let \(E\) be any infinite set of
unordered pairs of distinct primes. Then
\[
 S_E(b)=\sum_{\{p,q\}\in E}\frac1{b^{pq}-1}
\]
is irrational.
\end{theorem}

In particular, \(\sum_{\{p,q\}\in E}1/(2^{pq}-1)\) is irrational
no matter which infinitely many pairs are chosen. Erd\H{o}s and
Graham asked whether \(\sum_{m\in A}1/(2^m-1)\) is irrational for
every infinite set \(A\) of positive integers \cite[p.~62, (iii)]{eg}.
By unique factorization, Theorem~\ref{thm:main} answers their question
when \(A\) is any infinite subset of the squarefree products of two
primes. The question for unrestricted \(A\) remains open
(\href{https://www.erdosproblems.com/257}{Erd\H{o}s Problem~257}).
The theorem concerns unit weights and distinct primes, not signed
weights or prime squares.

It helps to think of a selected pair as an edge of a graph on the
primes. Our earlier one-class theorem \cite[Theorem~1]{oneclass}
allows an arbitrary infinite \emph{vertex} set, but then takes every
pair of vertices in that set. Our class-count theorem
\cite[Theorem~1]{manyclasses} can, for example, select pairs with one
red and one blue endpoint, but then takes \emph{every} red-blue pair.
Here two edges with the same endpoint colors need not receive the same
decision.

There are other ways for a selection to fall under earlier results.
The products \(2\cdot3,5\cdot7,11\cdot13,\ldots\) in the opening
pairing are pairwise coprime. Their reciprocals have finite sum,
since \(1/(pq)<1/p^2\) for each pair \(p<q\). Thus
the pairing alone already satisfies the criterion Erd\H{o}s proved
at base two \cite[p.~222]{erdos}. He also stated that coprimality
could be dropped. Cook gives a proof of this extension
\cite[Theorem~A.1]{cook}. For signed sums see \cite[Theorem~1]{sparse}.
Adding all pairs incident to \(2\) already makes the reciprocal sum
diverge.

In Section~\ref{sec:blocks} we divide the primes into infinitely many
finite blocks and take all pairs within each block. No rule based on
finitely many endpoint colors can select exactly these pairs. Indeed,
take an edge from each block and read its colors in increasing prime
order. Two edges in different blocks have the same color pair. The
smaller endpoint of the earlier edge and the larger endpoint of the
later edge would then also be selected, although they belong to
different blocks. Every prime in this example has finitely many
partners, yet the selection falls outside the sufficient criteria
of Cook and Ringer considered in Section~\ref{sec:blocks}.

For prime exponents, Tao and Ter\"av\"ainen proved the irrationality
of the all-prime sum at base two \cite[Theorem~1.3]{tt}. We use their
idea of combining integer tails and separating one retained
contribution from the others \cite[\S\S5.1--5.2]{tt}; see also
\cite[\S5]{powers}. For arbitrary edges, removing a prime divisor
changes the coefficient by the number of its \emph{neighbors} still
present. We will not make these numbers equal or assume that they
are small. Instead we construct many integer tests that share their
unknown neighbor counts. The prime input for constructing the tests
is the Green--Tao theorem on arithmetic progressions, not a
prime-correlation estimate.

\section{An integer tail and what division removes}\label{sec:tails}

Let \(F(y)\) count the selected edges whose two endpoints divide the
positive integer \(y\). Expanding each Lambert summand geometrically
and grouping its nonnegative terms gives
\[
 S_E(b)=\sum_{y\ge1}b^{-y}F(y).
\]
Indeed, an edge \(\{p,q\}\) contributes to the coefficient at \(y\)
exactly when \(pq\mid y\). If \(\omega(y)\) counts the distinct prime
divisors of \(y\), then
\(F(y)\le\binom{\omega(y)}2\ll(1+\log y)^2\), so the series
converges. Suppose it is rational and fix a positive integer \(L\)
with \(LS_E(b)\in\Z\). For every integer \(m\ge0\) we then have the
actual integer tail
\begin{equation}\label{eq:tail}
 \TT(m):=L\sum_{k\ge1}b^{-k}F(m+k)
      =b^mLS_E(b)-L\sum_{y=1}^m b^{m-y}F(y)\ \in\Z .
\end{equation}
We call \(k\) the depth in this tail.

For example, suppose the selected edges among \(2,3,5\) are
\(\{2,3\}\) and \(\{3,5\}\). At \(y=2\cdot3\cdot5^2\) both count.
Division by \(2\) erases the first edge but not the second: among the
other divisors only \(3\) is a neighbor of \(2\). Division by \(5\)
just once would erase nothing. In general write \(v\sim p\) if
\(\{v,p\}\in E\), and set
\[
 G_p(y)=\#\{v:v\text{ prime},\ v\mid y,\ v\sim p\}.
\]
When \(p\mid y\) and \(p\nmid y/p\), the vertex \(p\) disappears
on division, and
\begin{equation}\label{eq:delete}
 F(y/p)=F(y)-G_p(y).
\end{equation}
The hypothesis on the multiplicity of \(p\) will be enforced by
congruences. There is no hypothesis on its degree in the graph.

\paragraph{Why make several tests?}
In each signed combination of tails we will distinguish an early
contribution, known only up to a list of possibilities, and a later
term at which we can choose a contribution near zero or near \(1/2\).
For one test an unknown early value could undo either choice. For a
small example of what changes in several tests, suppose the early
vector modulo \(1\) is one of
\[
 (0,0,0,0),\qquad (1/2,1/2,1/2,1/2).
\]
Add the signal vector \((1/2,0,1/2,0)\). With \emph{either} early
vector, two coordinates are half-integers. This is true even if we
choose the early vector after seeing the signal. In the proof the
list is much larger. With \(D\) tests we have \(D\) bits to choose,
one per test. We will show that the logarithm of the number of
possible early vectors is small compared with \(D\).

Write
\[
 \dZ(t)=\min_{z\in\Z}|t-z|
\]
for distance to the nearest integer, also regarded as a function on
\(\R/\Z\). Our estimates will concern the average of these
\emph{distances}, not the distance of an average.

\section{Canceling the common edge count}\label{sec:inner}

Put \(K=4g\), where \(g\) will tend to infinity, and let
\(\kappa=K+1\), \(H=K^6\). Depths \(1,\ldots,K\) are early; we call
\(\kappa,\ldots,H\) the retained window. Each inner row will have a
pair \((u,v_u)\), a sign \(\sigma_u\), and a prime \(d_u=a+Au\).
For \(B_u=Av_u\) its start and the signed integer test are to be
\begin{equation}\label{eq:inner-test}
 m_u(x)=\frac{x-B_u}{d_u},\qquad
 I(x)=\sum_u\sigma_u\TT(m_u(x)).
\end{equation}
We will restrict \(x\) so that all starts are nonnegative integers.
At depth \(k\) the numerator of the argument is
\begin{equation}\label{eq:inner-shift}
 d_u(m_u(x)+k)=x+h_{u,k},\qquad
 h_{u,k}=kd_u-B_u=ka+A e_{u,k},\qquad e_{u,k}=ku-v_u .
\end{equation}
Equal early projections \(e_{u,k}\) give equal edge counts
\(F(x+h_{u,k})\) \emph{before} division. We need opposite signs to
cancel these common counts. At later depths we want distinct shifts
so we can mark just one argument.

We must also pay for all the rows in estimating the terms that do
not cancel. At base two, four more early depths reduce the remaining
geometric weight by \(1/16\). Using all sixteen signed subsets of
four directions would spend the whole saving. The four-depth array
of \cite[Lemma~4]{powers}, used for prime products in
\cite[\S\S2--4]{products}, needs only twelve rows per block.
Consequently the factor left after \(g\) blocks is
\begin{equation}\label{eq:saving}
 s\,2^{-K}=(12/16)^g,\qquad s=12^g.
\end{equation}
This exponential decay will absorb polynomially growing errors even
at the smallest base.

\begin{lemma}\label{lem:inner}
There are \(s\) signed rows with distinct nonnegative first
coordinates \(u\), with \(0\le v_u\le Ku\) and \(\sigma_u=\pm1\).
The zero row is \((0,0,+1)\). At each \(1\le k\le K\) the signs
sum to zero on every fiber of \(u\mapsto e_{u,k}\); at each
\(\kappa\le k\le H\) this map is injective. Both
\(\log(2+\max u)\) and \(\log(2+\max_{u,\,1\le k\le H}|e_{u,k}|)\)
are \(O(K\log K)\).
\end{lemma}

\begin{proof}
The signed subset construction uses direction binomials as in
Hajdu and Tijdeman \cite[\S2]{ht}. Take \(C=10(H+1)\). In block
\(t\), \(0\le t<g\), use four vectors of respective slopes
\(4t+1,\ldots,4t+4\) and first coordinates \((2,3,C,1)C^{2t}\).
Sign each subset sum of all the vectors by its parity. Toggling the
vector of slope \(k\le K\) preserves \(ku-v\) and reverses the sign.

Within a block, the first and fourth vectors add to the second in
both coordinates. The two copies at that sum cancel. After removing
the common scale and subtracting \(4t\) times the first coordinate
from the second, those three vectors leave the six digit pairs
\[
 (0,0),\ (1,4),\ (2,2),\ (4,10),\ (5,8),\ (6,12).
\]
The vector of slope \(4t+3\) gives an independent binary choice in
the next place. Thus \(12^g\) rows remain, all with distinct
\(u<C^{2g}\) and signs of magnitude one. Removing opposite copies
at an identical pair has not changed any signed projection sum.
The empty subset gives the positive zero row, and the slopes give
\(0\le v_u\le Ku\).

At retained \(k\), put \(w=k-4t\ge5\). The six low-place projection
digits are
\[
 0,\quad w-4,\quad 2w-2,\quad 4w-10,\quad 5w-8,\quad 6w-12 .
\]
They are strictly increasing, and the next digit is \(0\) or \(w-3\).
All digits lie in \([0,C)\), so the projection determines each block
choice. Finally \(2g\log C=O(K\log K)\) and
\(|e_{u,k}|\le(H+K)\max u\) through depth \(H\).
\end{proof}

\paragraph{The first prime progression.}
We reserve at most one graph vertex before choosing any row primes.
If the graph does not contain arbitrarily large complete bipartite
graphs \(K_{v,v}\) and has a vertex of infinite degree, fix one such
vertex \(p_c\). It will be used at the signals, not as a row prime.
Otherwise there is no reserved center. Here and below a biclique
\(K_{v,v}\) means a subgraph, not necessarily an induced subgraph.

We use the following consequence of Green and Tao
\cite[Theorem~1.1]{gt} twice. For a fixed finite set of nonnegative
indices, we can put primes at all those indices of one increasing
arithmetic progression, beyond any fixed cutoff. We can require the
step to be a multiple of a fixed positive integer and to exceed a
fixed bound. Indeed, take a sufficiently long nonconstant progression
of primes, drop an initial segment to pass the cutoff, and take a
subprogression at index spacing a sufficiently large multiple of the
given integer. Keep it long enough to cover all the indices and at
least two terms. Its initial term and step are coprime, since a
common divisor would divide two distinct prime terms. Neither the
initial term nor the step is independently prescribed.

Apply this consequence at the indices \(u\) of Lemma~\ref{lem:inner}
to obtain the primes \(d_u=a+Au\) with \(A>H\).
Require the primes to exceed \(H\), the reserved \(p_c\) if present,
and all \(|e_{u,k}-e_{v,k}|\) for \(k\le H\). These bounds have
already been fixed. Write \(\DD=\{d_u\}_u\) for the inner row primes.
The retained \(h_{u,k}\) in \eqref{eq:inner-shift} are distinct:
use the lemma at the same depth, and reduce modulo \(A\) at different
depths, since \((a,A)=1\) and \(H<A\). The selected shift will be
\(h_*=h_{0,\kappa}=\kappa a\).

Let \(W_0=\prod_u d_u^2\). The Chinese remainder theorem gives
\(x_0\bmod W_0\) satisfying \(x_0\equiv B_u\bmod d_u^2\) for each
\(u\). When \(x\equiv x_0\bmod W_0\), \(m_u(x)\) is a multiple of
\(d_u\). Thus \(d_u\) divides \(x+h_{u,k}\) exactly once through
depth \(H<d_u\). At retained depths no other \(d_v\) divides the
quotient either: \(d_v\mid x+h_{v,k}\), whereas
\[
 x+h_{u,k}\equiv A(e_{u,k}-e_{v,k})\not\equiv0\pmod{d_v}
 \qquad(v\ne u).
\]
Here \(d_v\nmid A\) and the nonzero difference has absolute value
less than \(d_v\). We do not need this last exclusion at early
depths.

Let \(A_K(x)\) denote the contribution from \(1\le k\le K\) to
\(I(x)\). Using \eqref{eq:delete} and canceling the common
\(F(x+h_{u,k})\) on each early fiber gives the exact remainder
\begin{equation}\label{eq:early-first}
 A_K(x)=-L\sum_{k=1}^K b^{-k}
                   \sum_u\sigma_u G_{d_u}(x+h_{u,k}).
\end{equation}
For a complete pair pattern one can work with counts of factors lost
on division. Here two row primes can have quite different neighbors.
The inner array has canceled the common \emph{edge count}, not these
neighbor counts.

\section{Sharing the early neighbor counts}\label{sec:outer}

We will run \(D\) tests on one sampling integer \(n\). The input to
test \(i\) will be \(x_i=(n-C_i)/q_i\equiv x_0\bmod W_0\), with a
new row prime \(q_i\) and a shift \(C_i\). Write
\[
 I_i(n)=I(x_i),\qquad A_i(n)=A_K(x_i).
\]
Give each test a bit \(\xi_i\in\{0,1\}\). Our aim is to prescribe
a term close to \(\xi_i/2\) at its selected position. The quantity
we shall estimate is
\begin{equation}\label{eq:distance}
 \mathcal M(n,\xi)=\frac1D\sum_{i=1}^D
                         \dZ\bigl(A_i(n)+\xi_i/2\bigr).
\end{equation}
Because each \(I_i(n)\) is an integer, small errors from the signals
and the ordinary terms will give a small mean for \(\mathcal M\).
On the other hand the bits can keep this mean positive if the
\emph{vector} of early contributions has a short enough list of
possibilities modulo \(1\).

Here is what a second array must buy. The neighbor count at \(x_i+h\)
in \eqref{eq:early-first} can be read at the numerator
\(q_i(x_i+h)=n+q_i h-C_i\), with a correction for the one vertex
\(q_i\). For an early \(h\) we want few different offsets \(q_i h-C_i\)
as \(i\) varies, so many tests read the same count. For retained
\(h\) we want every offset distinct, so prescribing a prime at one
signal does not prescribe it at another test.

\paragraph{A digit that identifies two choices.}
We will make the offsets at a fixed \(h\) depend on a projection
\(hU_i-V_i\). For a small example of one digit, take \(a=7\),
\(A=30\), and \(h=a+A=37\). Try the digit pair
\((z+20,7z+30z^2)\) for \(-20\le z\le20\). Its projection is
\[
 37(z+20)-(7z+30z^2)=740+30z(1-z).
\]
Thus \(z=-2\) and \(z=3\) give the same projection, \(560\).
In fact reflection \(z\mapsto1-z\) pairs all but the boundary choice
\(-20\), giving only \(21\) images of \(41\) inputs. The quadratic
digit lets the reflection center depend on \(h\). At a retained
shift the corresponding reflected choice will not be an integer.

\paragraph{The outer array.}
Put
\[
 R=20\bigl(1+\max_{u,\,1\le k\le H}|e_{u,k}|\bigr),\qquad
 N=2R+1,\qquad \ell=10K .
\]
Use \(K\ell\) places, \(\ell\) of each type \(j=1,\ldots,K\).
At a place of type \(j\) use the digit pair
\((z+R,ja z+A z^2)\), taking all integers \(-R\le z\le R\).
Two choices \(z,z'\) have projected difference
\begin{equation}\label{eq:digit}
 (z-z')\bigl(h-ja-A(z+z')\bigr).
\end{equation}
For early \(h=ka+A e_{u,k}\), a place of type \(k\) therefore
identifies \(z\) with \(e_{u,k}-z\) whenever both are in range.
Writing \(e=e_{u,k}\), there are \(N-|e|\) inputs whose reflection
is in range, with at most one fixed point. Even counting each
boundary input separately gives at most
\[
 |e|+\frac{N-|e|+1}{2}\le\frac34N
\]
images, since \(|e|\le R/20\) and \(R\ge20\).

At a retained \(h=h_{u,k}\), we have
\(h-ja\equiv(k-j)a\not\equiv0\bmod A\) for every type \(j\).
Thus \eqref{eq:digit} never vanishes for distinct inputs. Choose a
positive radix greater than \(N\) and than all absolute differences
in \eqref{eq:digit} at retained shifts. Sum the digit pairs times
successive powers of this radix to obtain \((U_i,V_i)\), using all
\[
 D=N^{K\ell}\quad\text{choices},\qquad
 \log D=O(K^3\log K)
\]
by Lemma~\ref{lem:inner}. The \(U_i\) are distinct nonnegative
integers. At a retained shift, equality of two projections forces
equality of the lowest projected digits by reduction modulo the
radix. Divide and repeat: the whole choices agree. This uses small
\emph{differences} of digits, not positivity of the projected digits.
At an early shift the product of the digit image sizes is an upper
bound even if there are further coincidences. We have proved
\begin{equation}\label{eq:outer-images}
 \begin{aligned}
 \#\{hU_i-V_i:1\le i\le D\}&\le D(3/4)^\ell
                  &&(h=h_{u,k},\ 1\le k\le K),\\
 i\longmapsto hU_i-V_i&\text{ is injective}
                  &&(h=h_{u,k},\ \kappa\le k\le H).
 \end{aligned}
\end{equation}

\paragraph{The second prime progression.}
Apply Green--Tao \cite[Theorem~1.1]{gt} by the subprogression
argument of Section~\ref{sec:inner}, now at the fixed indices \(U_i\).
Choose primes \(q_i=\alpha+\Delta U_i\) with the following requirements:
\begin{itemize}
\item The step \(\Delta\) is a multiple of \(W_0\), of every prime
at most \(2D\), and of \(p_c\) if reserved. It exceeds every
\(|h-h'|\) for shifts through depth \(H\).
\item Every prime \(q_i\) exceeds all inner row primes, the reserved
center if present, \(sH\), and all
\(\lvert h(U_i-U_j)-V_i+V_j\rvert\) for retained \(h\) and all
\(i,j\).
\end{itemize}
All these data are fixed \emph{before} choosing the progression.
Write \(\QQ=\{q_i\}_{i=1}^D\) for the outer row primes; this set is
disjoint from \(\DD\). We have \((\alpha,\Delta)=1\).
Set \(C_i=\Delta V_i\) and define the global offsets
\begin{equation}\label{eq:rho}
 \rho_{i,h}=q_i h-C_i=\alpha h+\Delta(hU_i-V_i).
\end{equation}
All retained offsets are distinct. For different retained \(h\)'s
reduce modulo \(\Delta\), using the strict difference bound and
\((\alpha,\Delta)=1\); for the same \(h\) use
\eqref{eq:outer-images}.

For each \(i\) choose \(t_i\bmod q_i\) avoiding all the residues
\(-h_{u,k}\) through depth \(H\); there are at most \(sH<q_i\)
of them. Impose the compatible congruences
\begin{equation}\label{eq:lifts}
 n\equiv\alpha x_0\pmod{W_0},\qquad
 n\equiv C_i+q_i t_i\pmod{q_i^2}\quad(1\le i\le D).
\end{equation}
Then \(x_i=(n-C_i)/q_i\equiv t_i\bmod q_i\), so \(q_i\nmid x_i+h\)
through \(H\). Also \(C_i\equiv0\) and \(q_i\equiv\alpha\bmod W_0\),
so the \emph{same} congruence \(x_i\equiv x_0\bmod W_0\) holds in
every test. With \(m_{iu}=m_u(x_i)\) we have the exact factorizations
\begin{equation}\label{eq:factorization}
 n+\rho_{i,h}=q_i(x_i+h)=q_i d_u(m_{iu}+k),
 \qquad h=h_{u,k}.
\end{equation}
We take \(n\) sufficiently large that the starts are nonnegative.

At retained depths the quotient \(m_{iu}+k\) is coprime to
\(\DD\cup\QQ\). The inner primes are excluded by the choice of \(x_0\);
the own outer prime \(q_i\) is excluded by \(t_i\). For \(j\ne i\)
the numerator satisfies
\[
 n+\rho_{i,h}\equiv
 \Delta\bigl(h(U_i-U_j)-V_i+V_j\bigr)\pmod{q_j}.
\]
The parenthesis is nonzero by retained injectivity in
\eqref{eq:outer-images}, has magnitude less than \(q_j\), and
\(q_j\nmid\Delta\).

\paragraph{The list of early vectors.}
At an early \(h=h_{u,k}\), adjoining \(q_i\) to \(x_i+h\) adds exactly
that vertex. It increases the \emph{linear} count \(G_{d_u}\) by
\(\ind_{d_u\sim q_i}\). With the inner deletion \eqref{eq:delete}
this gives
\begin{equation}\label{eq:two-divisions}
 F(m_{iu}+k)=F(x_i+h)-G_{d_u}(n+\rho_{i,h})
                                +\ind_{d_u\sim q_i}.
\end{equation}
Only the first term cancels on the inner fibers. The last term is
fixed, whether or not the two row primes are adjacent. We need not
delete any other row primes present at an early position.

For each fixed \(u,k\) with \(1\le k\le K\), make one entry for
each distinct offset \(\rho_{i,h_{u,k}}\) over \(i\). By
\eqref{eq:outer-images} and \eqref{eq:rho} there are at most
\(D(3/4)^\ell\) entries. Record in each entry the \emph{neighbor
count} \(G_{d_u}(n+\rho_{i,h_{u,k}})\) modulo \(b^K\). We do not
record the residue of the integer being factored. The coefficient
of the count in \(A_i(n)\) is \(-L\sigma_u b^{-k}\); changing a
count by \(b^K\) changes its contribution by an integer.
Allowing all possible fillings of these entries, and including the
fixed adjacency terms, gives a single list
\(\listV_K\subseteq(\R/\Z)^D\) containing every early vector
\((A_i(n)\bmod1)_i\). Its size satisfies
\begin{equation}\label{eq:list}
 \frac{\log|\listV_K|}{D}
 \le K^2(\log b)\,s(3/4)^\ell
 =K^2(\log b)\,[12(3/4)^{40}]^g=o(1).
\end{equation}
The list is defined before choosing any bits or sampling any integer.

\paragraph{What the bits can now force.}
Choose the \(\xi_i\) independently, each zero or one with equal
probability. For any \emph{fixed} \(v\in\listV_K\), at each
coordinate at least one of \(\dZ(v_i)\), \(\dZ(v_i+1/2)\) is at
least \(1/4\). If \(Q\) counts the coordinates with
\(\dZ(v_i+\xi_i/2)\ge1/4\), independence gives
\(\E 2^{-Q}\le(3/4)^D\). Hence
\[
 \Pr(Q<D/4)\le (2^{1/4}\,3/4)^D .
\]
By \eqref{eq:list}, the union of these exceptional events over the
entire list has probability \(o(1)\) as \(K\to\infty\).
For each sufficiently large \(K\), fix one choice of bits outside
this union. For every \(v\in\listV_K\), at least \(D/4\) coordinates
then have distance at least \(1/4\). Since the list contains the early
vector of every \(n\) satisfying \eqref{eq:lifts} for which the tests
are defined, we have
\begin{equation}\label{eq:lower}
 \mathcal M(n,\xi)\ge\tfrac1{16}\qquad\text{for every such }n .
\end{equation}
Later congruences will depend on these bits and can change which
early vector occurs. The same lower bound holds for every member
of the list.

\section{Prescribing one signal per test}\label{sec:signals}

We next realize the bits by prime divisibility. In test \(i\) the
signal is the position \((i,0,\kappa)\); its numerator is
\(n+\rho_{i,h_*}\), and its sign in the test is positive. We want
about \(b^\kappa/(2L)\) prescribed edges there when \(\xi_i=1\),
and none when \(\xi_i=0\). Set
\[
 N_0=\left\lfloor\frac{b^\kappa}{2L}\right\rfloor
\]
and take \(K\) large enough that \(N_0\ge1\).

Choose a cutoff exceeding the primes in \(\DD\cup\QQ\), the reserved
center if present, the number of all retained positions over all
tests, and every absolute difference of two retained offsets
\(\rho_{i,h}\). This is a finite choice made after both progressions
are fixed. A \emph{large mark} \(\pi\) will be a prime beyond this
cutoff. We build disjoint sets \(T_i\) of large marks. Write \(e(T)\)
for the number of induced edges on a vertex set \(T\).

One more prime divisor at the signal could be adjacent to every
mark there. If this adds \(N_0\) edges, it changes the signal by
about \(1/2\), as much as switching its bit. When the graph has
large bicliques, we can obtain \(N_0\) edges on only
\(O(\sqrt{N_0})\) marks, which limits the effect of each extra prime.
When the graph forbids a fixed biclique, we can use more marks:
only finitely many outside primes have many neighbors among them,
and we can exclude those primes from the signals.

\paragraph{Graphs with arbitrarily large bicliques.}
Let \(t=\lceil\sqrt{N_0}\rceil\). After excluding any finite set of
vertices we can still find a \(K_{t,t}\), by starting with larger
sides. Its union has at least \(t^2\) induced edges, regardless of
edges within the sides. Add its vertices one at a time until the
induced count first reaches \(N_0\). The last vertex adds at most
\(2t\) edges. Use the resulting set for \(T_i\) and repeat, excluding
all earlier choices. Then
\begin{equation}\label{eq:biclique}
 |T_i|\le2t,\qquad N_0\le e(T_i)\le N_0+2t .
\end{equation}

\paragraph{Graphs forbidding a biclique.}
Otherwise fix \(r\ge2\) such that the graph has no \(K_{r,r}\).
If all degrees are finite, choose an induced matching of \(DN_0\)
edges beyond the cutoff. Indeed deleting the finitely many vertices
up to the cutoff costs only finitely many edges. After each new edge,
delete both endpoints and their neighbors; this again costs finitely
many edges and prevents any extra edge between chosen pairs.
Group the matching into \(N_0\) edges for each \(i\), taking their
endpoints for \(T_i\). Then \(e(T_i)=N_0\).

If there is a vertex of infinite degree, use the center \(p_c\)
reserved before the first progression. There are infinitely many
neighbors beyond the cutoff. There is no clique of size \(2r\),
so the finite Ramsey theorem, applied to a sufficiently large
finite set of those neighbors, gives \(DN_0\) independent ones.
Partition these leaves into sets \(T_i\) of size \(N_0\). The center
will be present at every signal. When the leaves of \(T_i\) are
present too, they give \(e(\{p_c\}\cup T_i)=N_0\) edges.

Let \(T\) be the union of the \(T_i\), together with \(p_c\) when
used. Write \(e_i\) for the induced count just constructed for the
on-state of signal \(i\). In all cases, uniformly in \(i\),
\begin{equation}\label{eq:signal-size}
 \left|Lb^{-\kappa}e_i-\tfrac12\right|=O_L(b^{-\kappa/2})
\end{equation}
by \eqref{eq:biclique} or by \(e_i=N_0\).

In the biclique-free cases the primes to be excluded are
\[
 \BB=\{p\notin T\cup\DD\cup\QQ:\ p\text{ has at least \(r\) neighbors
 in }T\}.
\]
Any \(r\)-subset of \(T\) has at most \(r-1\) common neighbors
outside \(T\), so
\begin{equation}\label{eq:exception-set}
 |\BB|\le(r-1)\binom{|T|}{r}.
\end{equation}
We exclude these exceptional primes at the signals. Row primes do
not have to satisfy a degree bound: both families are already absent
from the retained quotients. In the unbounded-biclique case take
\(\BB=\varnothing\).

\paragraph{Realizing the choices by congruences.}
For each large mark \(\pi\in T_i\), prescribe
\(n\equiv-\rho_{i,h_*}\bmod\pi\) if \(\xi_i=1\). If \(\xi_i=0\),
choose a residue avoiding the negatives of \emph{all} retained offsets
in all tests. The cutoff makes the latter choice possible and ensures
that the active residue hits only the intended signal. A mark is not
a row prime, so by \eqref{eq:factorization} it divides the quotient
at each position it hits. If the center is used, prescribe
\(n\equiv-\alpha h_*\bmod p_c\). Since \(p_c\mid\Delta\), this hits
every signal. It may also hit ordinary retained positions, where it
is at most a lone marked vertex. No separation of marks is claimed
at early depths or beyond \(H\).

At each \(p\in\BB\), choose \(n\bmod p\) independently and
uniformly among the residues avoiding all
\(-\rho_{i,h_*}\bmod p\). If \(p\le2D\) these residues coincide
because \(p\mid\Delta\). If \(p>2D\) there are at most \(D<p/2\)
of them. Thus there is always an allowed residue, and the probability
of any particular residue is at most \(2/p\).

The Chinese remainder theorem combines these prescriptions with
\eqref{eq:lifts}. The modulus is the same for every choice:
\begin{equation}\label{eq:W}
 W=W_0\prod_i q_i^2\prod_{\pi\in T}\pi\prod_{p\in\BB}p .
\end{equation}
Only the \emph{number} of its prime factors needs a size estimate.
We have \(|T|\ll 1+D b^\kappa\) and
\(\omega(W)=s+D+|T|+|\BB|\). It follows from
\eqref{eq:exception-set} and \(\log D=O(K^3\log K)\) that
\begin{equation}\label{eq:PK}
 P_K:=1+\log(2+sD)+\log(2+\omega(W))=O_{b,r}(K^3\log K),
\end{equation}
with no dependence on \(r\) in the unbounded-biclique case. No
comparable bound on \(W\) is asserted.

\section{One sample for all the shifts}\label{sec:sample}

Averaging over a whole progression need not give a bounded second
moment for the number of prime divisors as the interval grows.
Instead we choose a common subset of the progression. In successive
ranges of primes we exclude divisors at the first few depths of
\emph{every} row. The bound must depend at most logarithmically on the
number of rows; that number will be \(sD\). The sizes of the shifts
and of the modulus may affect how far out we take the interval, but
not the constant in the moment bound.

\begin{lemma}\label{lem:moment}
Fix \(M\ge1\) integer affine functions \(w_l(k)\), \(1\le l\le M\),
and a residue class modulo an integer \(W\ge1\), not necessarily a
reduced class. Put \(J=\lceil10\log\log X\rceil\), using natural
logarithms. For all sufficiently large \(X\) there is a nonempty
subset of this class in \((X,2X]\) such that uniform sampling from
the subset gives, simultaneously for \(l\le M\) and \(1\le k\le J\),
\begin{equation}\label{eq:moment}
 \E(1+Z_{l,k})^2\le C\bigl(k+\log(2M)\bigr)^2,\qquad
 Z_{l,k}=\#\{p:p\nmid W,\ p\mid n+w_l(k)\}.
\end{equation}
The constant \(C\) is absolute. The threshold for \(X\) may depend
on all the fixed data.
\end{lemma}

\begin{proof}
Write \(z_j=X^{2^{-j}}\), \(j\ge0\), and let \(j_1\) be the last
\(j\) with \(z_j\ge2\). We use blocks \(z_{j+1}<p\le z_j\)
from \(j_0=\lceil C_0\log(2M)\rceil\) through \(j_1\). The absolute
constant \(C_0\) will be chosen below, before taking \(X\) large.
Omit \(p\mid W\). At each remaining \(p\) in block \(j\), forbid the
distinct residues
\[
 -w_l(t)\pmod p,\qquad
 1\le l\le M,\qquad 1\le t\le\min(j,\lfloor p/(2M)\rfloor).
\]
The upper bound on \(t\) ensures that the number \(\nu_p\) of
forbidden residues is at most \(\min(Mj,p/2)\). We use as our sample
the integers that avoid all the forbidden residues.

\paragraph{Survival in the independent residue model.}
First choose a uniform residue independently at each block prime.
The expected number of forbidden hits in block \(j\) is
\(\mu_j=\sum\nu_p/p\le4Mj\). To see the constant, for \(m=\lfloor
z\rfloor\ge2\) we have
\[
 \sum_{p\le m}\lfloor m/p\rfloor\log p\le\log(m!)\le m\log m .
\]
Since \(\lfloor m/p\rfloor\ge m/(2p)\), this bounds
\(\sum_{p\le z}(\log p)/p\) by \(2\log z\), and hence
\(\sum_{\sqrt z<p\le z}1/p\le4\).
The model survival probability in the block is
\(P_j=\prod(1-\nu_p/p)\ge\exp(-2\mu_j)\).

We need bounds for survival that involve short lists of congruences
and hence can be transferred to an interval. In block \(j\) we will
retain intersections involving at most \(64Mj\) primes. Since each
prime is at most \(X^{2^{-j}}\), its choice contributes at most
\(2^{-j}\) to the exponent of \(X\) in our count of congruences.
Starting at a sufficiently large multiple \(j_0\) of \(\log(2M)\)
keeps the sum of these costs, \(\sum_{j\ge j_0}64Mj2^{-j}\), small.
The omitted
\(j_0\) blocks cost only \(O(\log(2M))\) in reciprocal prime mass,
by the bound of four per block.

If \(N_j\) is the number of hits in the block, let \(U_j,L_j\)
be the alternating sums
of \(\binom{N_j}{m}\), starting at \(m=0\) and ending respectively
at the even order \(a_j=64Mj\) and at \(a_j-1\).
The Bonferroni inequalities put the indicator of \(N_j=0\) between
\(L_j\) and \(U_j\); in particular \(U_j\ge0\). Their gap is
\(\binom{N_j}{a_j}\). In the model its mean is at most
\[
 \frac{\mu_j^{a_j}}{a_j!}
 \le \left(\frac{\exp(1)\mu_j}{a_j}\right)^{a_j}
 \le 2^{-j-6}P_j.
\]
The last inequality uses \(\mu_j\le4Mj\) and \(P_j\ge e^{-8Mj}\).

The product survival indicator is bounded above by \(\prod_jU_j\)
and below by
\[
 \prod_jU_j-\sum_j (U_j-L_j)\prod_{d\ne j}U_d .
\]
Indeed, telescope the difference between the upper product and the
product of the actual indicators, which are nonnegative and bounded
by their upper factors. Write \(P'=\prod_jP_j\). Independence of the
blocks in the model gives mean at most \(2P'\) for the upper
expression and at least \(0.9P'\) for the lower one: the relative
gaps have sum \(\sum_{j\ge j_0}2^{-j-6}<1/32\).

\paragraph{Transferring the bounds to the progression.}
In either expression expand a forbidden hit at a prime into its
individual residue indicators. Each resulting specification prescribes
one residue at each of a set of distinct primes outside \(W\).
Its probability in the progression in \((X,2X]\) differs from its
model probability by \(O(W/X)\), with an absolute constant, by the
Chinese remainder theorem and counting consecutive progression
indices. The number of specifications, counting multiplicity and
ignoring signs, is at most
\begin{equation}\label{eq:terms}
 O(1+j_1)\prod_{j=j_0}^{j_1}(1+Mj z_j)^{a_j}.
\end{equation}
Indeed a block term uses at most \(a_j\) primes, with at most \(Mj\)
residue choices per prime.

Now choose \(C_0\) sufficiently large, absolutely, that
\(\sum_{j\ge j_0}64Mj\,2^{-j}\le1/16\) for every \(M\ge1\).
Keep \(M,W\) and the rows fixed and take \(X\) large, in particular
with \(j_1\ge j_0\). The logarithm in \eqref{eq:terms} costs at most
\(\tfrac1{16}\log X+o_M(\log X)\): the additional sum
\(\sum_{j\le j_1}a_j\log(1+Mj)\) is \(o_M(\log X)\) since
\(j_1=O(\log\log X)\). The total transfer error is therefore at most
\(X^{-7/8}\) eventually. On the other hand
\[
 P'\ge\exp\bigl(-O(M(1+j_1)^2)\bigr)=X^{-o_M(1)} .
\]
The progression survival probability is at least \(P'/2\) for all
sufficiently large \(X\). In particular the common sample is nonempty.

We also need an upper bound on the sample probability of a
congruence \(n\equiv c\bmod f\), for squarefree \(f\) coprime to \(W\)
with at most two prime factors. For an upper bound, drop the sieve
exclusions at those factors. The new model survival product is at
most \(4P'\), because each removed factor was at least \(1/2\).
The upper truncation still has model mean at most twice the new
product. Imposing \(c\bmod f\) multiplies the main term of each
remaining specification by \(1/f\), with the same absolute counting
error \(O(W/X)\). Dividing the resulting bound by the survival lower
bound \(P'/2\) gives
\begin{equation}\label{eq:sieved-prob}
 \Pr_{\rm sample}(n\equiv c\bmod f)\ll \frac1f+X^{-2/3}
\end{equation}
with an absolute constant, uniformly in \(f,c\). Here
\(X^{-7/8}/P'\le X^{-2/3}\) eventually at fixed data.

\paragraph{The surviving prime divisors at one position.}
Fix \(l,k\) in the stated range and set \(j_*=\max(j_0,k)\).
No off-\(W\) prime in \([2Mk,z_{j_*}]\) can divide \(n+w_l(k)\)
on the sample. Such a prime lies in a block with \(j\ge k\) and
\(\lfloor p/(2M)\rfloor\ge k\), so that very residue was forbidden.
The reciprocal mass of the remaining candidate primes up to
\(X^{1/8}\) is \(O(k+\log(2M))\), absolutely. Below \(2Mk\) use the
harmonic sum, and from \(z_{j_*}\) up to \(X\) use at most \(j_*\)
blocks of reciprocal mass at most four each. This bound also works
when \(z_{j_*}<2\).

Expand the first and second factorial moments of the count of these
small prime divisors. Use \eqref{eq:sieved-prob} with \(f=p\) and
with \(f=pp'\) for distinct primes. The main terms are bounded by an
absolute constant times the candidate reciprocal mass and its square,
respectively. The total additive error is
\(O((X^{1/8}+X^{1/4})X^{-2/3})\). Finally
\(0<n+w_l(k)\le3X\) throughout the range for sufficiently large
\(X\), since the rows are fixed and affine and \(k\le J\). Taking
the product of the prime divisors above \(X^{1/8}\) bounds their
number by an absolute constant. These estimates give
\eqref{eq:moment} on one and the same sample.
\end{proof}

\section{Estimating the average distance}\label{sec:finish}

Keep the bits fixed as in \eqref{eq:lower}. Every admissible \(n\)
has average distance at least \(1/16\). To obtain a contradiction
we will bound that same average from above. First sample the
exceptional residues at the primes in \(\BB\) as in
Section~\ref{sec:signals}. Then sample \(n\) uniformly from the
subset given by Lemma~\ref{lem:moment} for the resulting progression.
At fixed \(K\) there are only finitely many such progressions. Take
\(X\) large enough for the lemma to apply to all of them, with
\(J>H\) and \(0\le m_{iu}\le3X\).

Use \(M=sD\) and the affine shifts
\(w_{iu}(k)=\rho_{i,h_{u,k}}=q_i(kd_u-B_u)-C_i\).
Let \(Z_{iu,k}\) count the off-\(W\) prime factors of the shifted
numerator. By \eqref{eq:factorization} they are exactly the
off-\(W\) prime divisors of the quotient. Conditionally on each
progression, \eqref{eq:moment} gives
\[
 \E(1+Z_{iu,k})^2\ll (k+\log(2sD))^2 \qquad(k\le J)
\]
with the same absolute constant. At a given position let \(Y\) count
the prime divisors from \(\BB\). This count depends only on the
exceptional residues. Its indicators are independent across
\(p\in\BB\), and its mean satisfies
\(\mu\le\sum_{p\in\BB}2/p\ll1+\log(2+|\BB|)\), by the harmonic
bound for distinct integers. Thus
\(\E(1+Y)^2\le1+3\mu+\mu^2\). No independence of \(Y\) and \(Z_{iu,k}\)
is required.

\paragraph{The retained window.}
At a nonsignal position there are no row primes and at most the
common center among the marks. The quotient has at most
\(1+Y+Z_{iu,k}\) distinct prime divisors, so
\[
 \E F(m_{iu}+k)\ll (k+P_K)^2 .
\]
At the signal of test \(i\) there are no exceptional primes or row
primes. The marks present induce exactly \(\xi_i e_i\) edges; when
the bit is zero, even a center by itself contributes no edge.
Writing \(Z=Z_{i0,\kappa}\), we have
\begin{equation}\label{eq:signal-error}
 0\le F(m_{i0}+\kappa)-\xi_i e_i\le Z^2+\lambda Z ,
 \qquad
 \lambda=
 \begin{cases}
  2\lceil\sqrt{N_0}\rceil,&\text{in the unbounded-biclique case},\\
  r-1,&\text{if \(K_{r,r}\) is forbidden}.
 \end{cases}
\end{equation}
The quadratic term counts edges among the outside vertices. In the
first case use the size of the on-set to bound the neighbors of an
outside vertex among the marks. In the second case every such vertex
has fewer than \(r\) neighbors even in the whole set \(T\), by the
definition of \(\BB\).

\paragraph{After the retained window.}
For \(H<k\le J\) we allow all fixed primes to occur and use
\(F(m_{iu}+k)\le(\omega(W)+Z_{iu,k})^2\). Beyond \(J\), use
\(F(m_{iu}+k)\ll(1+\log(3X+k))^2\) on every sample. The absolute
tail summed over the \(s\) rows of one test is then at most
\begin{equation}\label{eq:far}
 O_{b,L}\!\left(s b^{-J}
       \big((1+\log X)^2+(J+1)^2\big)\right)=o_{X\to\infty;K}(1).
\end{equation}
For the estimate write \(k=J+t\) and sum the geometric weights
against \(1+t^2\). For the limit note that \(10\log 2>2\).

\paragraph{One estimate per test.}
Subtract the early contribution and the prescribed signal from
\(I_i(n)\). By integrality,
\(\dZ(A_i(n)+\xi_i/2)\le|I_i(n)-A_i(n)-\xi_i/2|\).
The signal row has sign \(+1\). Using \eqref{eq:signal-size},
\eqref{eq:signal-error}, \eqref{eq:far}, and
\(\sum_{k>a} b^{-k}(k+P_K)^2\ll_b b^{-a}(a+P_K)^2\), we get
\begin{align}
 \E\,\dZ(A_i(n)+\xi_i/2)
 &\ll_{b,L} b^{-\kappa/2}
       +s b^{-K}(K+P_K)^2
       + b^{-\kappa}\lambda(K+P_K) \notag\\
 &\quad +s b^{-H}\bigl(\omega(W)^2+(H+P_K)^2\bigr)
       +o_{X\to\infty;K}(1).
 \label{eq:upper}
\end{align}
The \(b^{-K}\) term includes the quadratic error at the signal.
The linear error \(\lambda Z\) occurs only once in test \(i\);
there \(\E Z\ll K+P_K\). In particular the estimate sums over \(s\)
inner rows, not over the \(D\) tests.

First take \(X\to\infty\) with \(K\) and its progressions fixed.
Then let \(K=4g\to\infty\). The bound is uniform in \(i\).
Indeed \(s b^{-K}\le(12/16)^g\) by \eqref{eq:saving} and \(P_K\)
is polynomially bounded by \eqref{eq:PK}. Also
\(\lambda=O(b^{\kappa/2}+1)\) or is fixed, and \(H=K^6\) absorbs
even \(\omega(W)^2\) since \(\log(2+\omega(W))=O_{b,r}(K^3\log K)\).
Thus averaging \eqref{eq:upper} over \(i\) gives
\[
 \lim_{g\to\infty}\ \limsup_{X\to\infty}\E\mathcal M(n,\xi)=0 .
\]
This contradicts \eqref{eq:lower}. The contradiction concerns mean
absolute distance; it does not require one sample on which every
test has small error. We conclude that no positive \(L\) makes
\(LS_E(b)\) an integer, proving Theorem~\ref{thm:main}.

\section{A block support and two sufficient criteria}\label{sec:blocks}

Here is an example using every prime in which there is no vertex of
infinite degree. List the primes in order, group them into consecutive
pairs, and take the shortest initial run of whole pairs whose primes
have reciprocal sum at least one. This is the first block. Repeat
with the unused pairs. Divergence of the prime reciprocal sum makes
each block finite; the sum \(s_B=\sum_{p\in B}1/p\) of any block
satisfies \(1\le s_B<2\), since the last pair adds less than one.
Select all edges within each block and none between blocks, and let
\(T\) now denote their exponent support. Each block contributes
\[
 \sum_{\substack{p<q\\p,q\in B}}\frac1{pq}
 =\tfrac12\left(s_B^2-\sum_{p\in B}p^{-2}\right)
 \ge\tfrac12s_B(s_B-\tfrac12)\ge\tfrac14 .
\]
The reciprocal sum of \(T\) is therefore infinite, but the reciprocal
sum of the partners of any one prime is at most two.

We compare this example only with Cook's mixed support criterion
\cite[Theorems~1.2, 3.1 and 4.1]{cook} and Ringer's vanishing
fractional-moment hypothesis \cite[Theorem~9.6, (9.2)]{ringer}.
For a support \(T\) of distinct-prime products, both require
\begin{equation}\label{eq:rare}
 D_R(T):=\sup_{X\ge1}\frac1X
  \#\{n\le X:\text{some }a\in T,\ a>R,\text{ divides }n\}
 \longrightarrow0 ,
\end{equation}
where \(n\) ranges over positive integers. For Ringer's hypothesis,
the indicator in this count is bounded by any fixed positive power
of the number of such divisors, whose mean is required to vanish
uniformly in \(X\).

For Cook's mixed criterion, first consider the part covered by the
weighted reciprocal condition. For a fixed finite prime set \(P\),
the \(P\)-part \(h_P(a)\) of a squarefree pair product divides
\(\prod_{p\in P}p\). Thus \(h_P(a)/(b^{h_P(a)}-1)\) is bounded
away from zero on these products. The selected pairs in the weighted
part have finite reciprocal sum, and the tail of this sum bounds
their contribution to \eqref{eq:rare}. For the other part, the
criterion supplies a cover by finite sets \(F_j\) with divisor
majorants
\[
 f_{F_j}(n)^{\alpha_j}\le\sum_{d\mid n}c_{j,d},\qquad
 f_F(n)=\#\{a\in F:a\mid n\},\qquad
 C_j=\sum_d c_{j,d}/d ,
\]
where \(0<\alpha_j\le1\) and \(c_{j,d}\ge0\). The cover cost implies
\(\sum_j C_j<\infty\), also for the positive weights in
\cite[\S3.3]{cook}: the cost multiplier
\(\eta_j^{-\alpha_j}/(2^{\alpha_j}-1)\) is at least one for
\(0<\eta_j\le1\). Once \(R\) exceeds every element of the first
\(m\) sets, the indicator for the covered tail is at most
\(\sum_{j>m}f_{F_j}(n)^{\alpha_j}\). Its initial-interval mean is
at most \(\sum_{j>m}C_j\), since the mean of \(\ind_{d\mid n}\)
is at most \(1/d\). This proves the necessity of \eqref{eq:rare}
for the mixed criterion, even if the covering sets also contain
other kinds of exponents.

For our block support, \(D_R(T)=1\) for every \(R\). To see this,
take a finite \(F\subset T\cap(R,\infty)\) of arbitrarily large
reciprocal mass \(\mu=\sum_{a\in F}1/a\). On a full period of
length \(\operatorname{lcm}(F)\), prime divisibility indicators at
the primes involved are independent with means \(1/p\). Hence
\(\E f_F=\mu\). Disjoint edges have zero covariance; edges \(pq,pr\)
sharing \(p\) have covariance at most \(1/(pqr)\). It follows that
\[
 \operatorname{Var}(f_F)
 \le \mu+\sum_p\frac1p\left(\sum_{q:pq\in F}\frac1q\right)^2
 \le 5\mu .
\]
For the last inequality use the partner bound two and note that the
linearized double sum counts each \(1/(pq)\) twice. Chebyshev's
inequality gives \(\Pr(f_F>0)\ge1-5/\mu\). By periodicity this is
also a lower bound for the natural density of integers divisible by
some \(a\in F\). At each fixed cutoff \(R\) we can make \(\mu\)
arbitrarily large. Hence the proportion of integers \(n\le X\)
having a selected product \(a>R\) as a divisor tends to one as
\(X\to\infty\). In particular \(D_R(T)=1\), so neither of the two
criteria applies to this example.

\section*{Verification}

An independent AI audit checked the research proof before this paper
was drafted. A separate December~11, 2026 audit of the original
fourteen-page draft reviewed the mathematics and exposition and found no gap
in Theorem~\ref{thm:main} or in the comparison in Section~\ref{sec:blocks}.

The projection checker tests the three-quarters bound following
\eqref{eq:digit} on 975 digit cases and both parts of
\eqref{eq:outer-images} on a two-place array of \(41^2\) rows.
It also checks the two-division identity \eqref{eq:two-divisions}
in 27,648 cases. A separately written checker repeats these tests,
allows all ordered choices of division primes, and checks the signed
rows, both sets of congruences, and the block variance on finite examples.
From the root of the extracted companion archive, run
\begin{verbatim}
python3 checks/check_compression.py
python3 checks/verify_audit.py
\end{verbatim}
Both programs use Python's standard library. The archive's README
links the expected output of each command.


\begin{thebibliography}{99}

\bibitem{cook}
W.~Cook, \emph{Irrationality criteria for Lambert subseries},
September 30, 2026.
\href{https://wcook04.github.io/practical-formal-verification/papers/erdos-257-mersenne-support-subseries.pdf}{Author's manuscript}.

\bibitem{erdos}
P.~Erd\H{o}s, On the irrationality of certain series,
\emph{Math.\ Student} \textbf{36} (1968), 222--226 (issued 1969).
\href{https://users.renyi.hu/~p_erdos/1969-09.pdf}{Author's archive}.

\bibitem{eg}
P.~Erd\H{o}s and R.~L.~Graham, \emph{Old and New Problems and
Results in Combinatorial Number Theory}, Monographies de
l'Enseignement Math\'ematique \textbf{28}, Geneva, 1980.
\href{https://mathweb.ucsd.edu/~ronspubs/80_11_number_theory.pdf}{Authors' archive}.

\bibitem{gt}
B.~Green and T.~Tao, The primes contain arbitrarily long arithmetic
progressions, \emph{Ann.\ of Math.} \textbf{167} (2008), 481--547.
\href{https://doi.org/10.4007/annals.2008.167.481}{doi:10.4007/annals.2008.167.481}.

\bibitem{ht}
L.~Hajdu and R.~Tijdeman, Algebraic aspects of discrete tomography,
\emph{J.\ reine angew.\ Math.} \textbf{534} (2001), 119--128.
\href{https://doi.org/10.1515/crll.2001.037}{doi:10.1515/crll.2001.037}.

\bibitem{ringer}
S.~Ringer, \emph{The Erd\H{o}s--Borwein constant and the digits of
Lambert series}.
\href{https://hexagonmath.org/2612.01141v1}{Hexagon 2612.01141v1}.

\bibitem{tt}
T.~Tao and J.~Ter\"av\"ainen, \emph{Quantitative correlations and
some problems on prime factors of consecutive integers}.
\href{https://arxiv.org/abs/2512.01739v2}{arXiv:2512.01739v2}.

\bibitem{sparse}
twinheterodox, \emph{Rational relations among sparse Lambert sums}.
\href{https://hexagonmath.org/2611.01392v1}{Hexagon 2611.01392v1}.

\bibitem{powers}
twinheterodox, \emph{Prime Lambert sums at powers of one base}.
\href{https://hexagonmath.org/2611.01468v1}{Hexagon 2611.01468v1}.

\bibitem{products}
twinheterodox, \emph{Lambert sums over products of distinct primes}.
\href{https://hexagonmath.org/2612.00132v1}{Hexagon 2612.00132v1}.

\bibitem{oneclass}
twinheterodox, \emph{Independent Lambert sums over prescribed prime
classes}.
\href{https://hexagonmath.org/2612.01085v1}{Hexagon 2612.01085v1}.

\bibitem{manyclasses}
twinheterodox, \emph{Linear independence of Lambert sums for arbitrary
disjoint sets of primes}.
\href{https://github.com/twinheterodox/lambert-series-and-recurrences/tree/main/arbitrary-prime-classes}{Manuscript in the author's repository}.

\end{thebibliography}
\end{document}